\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=154mm,textheight=236mm,centering,footskip=9mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A Frobenius subspace theorem and irrationality exponents of algebraic Laurent series (Version 5)},
pdfauthor={Yann Bugeaud and Yining Hu},
pdfsubject={Diophantine approximation in positive characteristic},
pdfkeywords={Subspace theorem, Frobenius, Laurent series, irrationality exponents, continued fractions},
pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Kinf}{K_\infty}
\newcommand{\cL}{\mathcal E}
\newcommand{\xx}{\mathbf x}

\newcommand{\MS}{\mathcal M_S}
\newcommand{\PoleSpace}{\mathcal L}

\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace}

\title[Frobenius and irrationality exponents]{A Frobenius subspace theorem and irrationality\\
exponents of algebraic Laurent series}
\author{Yann Bugeaud}
\address[Yann Bugeaud]{Universit\'e de Strasbourg, CNRS, IRMA UMR 7501,
Strasbourg, France}
\author{Yining Hu}
\address[Yining Hu]{Institute for Advanced Study in Mathematics,
Harbin Institute of Technology, Harbin, PR China}

\date{5}
\AddToHook{cmd/@settitle/before}{\global\topskip=12pt\relax}
\begin{document}
\raggedbottom
\setlength{\parskip}{1.2pt plus .2pt}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 1pt}
\emergencystretch=1.5em
\allowdisplaybreaks[1]
\clubpenalty=10000 \widowpenalty=10000

\begin{abstract}
Over any field $k$ of characteristic $p>0$, every irrational Laurent
series in $k((X^{-1}))$ algebraic over $k(X)$ has a rational
irrationality exponent. For a reduced approximation of denominator
degree $N$, let $E$ be the order of its error at infinity.
For each $\varepsilon>0$, the ratios $E/N\ge2+\varepsilon$ lie
within $O(N^{-1/2})$ of a finite set of rational numbers.
We prove a subspace theorem in which the exceptional hyperplanes
belong to finitely many families. Their coefficients are sums of
terms $AB^{p^m}$ with fixed $A,B$ and $p^m$ comparable to the
logarithmic height of the point. The proof combines a common shift
of the local orders with an elementary count of functions with
bounded poles.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Which irrationality exponents occur for algebraic Laurent series
in positive characteristic? Mahler's example~\cite{Mahler} attains
the Liouville bound. Thakur~\cite{T} and Schmidt~\cite{S} realized
every rational number at least two when the algebraic degree may vary.
We prove the converse and describe the exponents of all sufficiently
good approximations.

\subsection{Approximation exponents}
Let $k$ be a field of characteristic $p>0$. Put
$K=k(X)$ and $\Kinf=k((X^{-1}))$. For $f=\sum_{j\le J} f_j X^j$ with $f_J\ne0$, set $v(f)=-J$ and
$|f|=\exp(-v(f))$. We use $v(0)=+\infty$ and $\deg 0=-\infty$.
Thus $v$ is the order at infinity and $|X|=e$.

Fix $\alpha\in\Kinf\setminus K$ algebraic over $K$. Write $P/D$ for
a reduced fraction with $P,D\in k[X]$ and $D$ monic. Put
\[
 N=\deg D,\qquad E=v(\alpha-P/D).
\]
For $N>0$, the exponent of this approximation is $E/N$, since
$|\alpha-P/D|=|D|^{-E/N}$. The irrationality exponent is
\begin{equation}\label{mudef}
 \mu(\alpha)=\limsup_{\deg D\to\infty}
             \frac{v(\alpha-P/D)}{\deg D}.
\end{equation}
Let $\cL(\alpha)$ be the set of real limits of $E/N$ along sequences
of reduced fractions with $N\to\infty$.

\begin{theorem}\label{main}
Let $\alpha\in k((X^{-1}))\setminus k(X)$ be algebraic over $k(X)$.
For each $\varepsilon>0$ there exist a nonempty finite set
$S_\varepsilon\subset\QQ$ and a constant $C_\varepsilon>0$, depending
only on $\alpha$ and $\varepsilon$, such that for every reduced
fraction $P/D$ of sufficiently large denominator degree $N$ one has
\begin{equation}\label{qapprox}
 E\ge(2+\varepsilon)N
 \quad\Longrightarrow\quad
 \min_{\xi\in S_\varepsilon}|E/N-\xi|\le C_\varepsilon N^{-1/2}.
\end{equation}
For every $\delta>0$, the set $\cL(\alpha)\cap[2+\delta,\infty)$
is a finite subset of $\QQ$. In particular, $\mu(\alpha)$ is rational.
\end{theorem}

In~\eqref{qapprox} we use the real absolute value. Section~\ref{cf}
completes the description of the spectrum.

\begin{corollary}\label{spectrum}
For each field $k$ of characteristic $p>0$,
\[
 \big\{\mu(\alpha):\alpha\in k((X^{-1}))\setminus k(X),\
     \alpha\ \text{algebraic over } k(X)\big\}
     =\QQ\cap[2,\infty).
\]
\end{corollary}

The question about irrational values appears in
Thakur~\cite[pp.~285--286]{T} and in Kim, Thakur and
Voloch~\cite[Section~0.2]{KTV},
where the algebraic degree is fixed. Adamczewski~\cite[Section~5]{A}
discusses the expected equality in Corollary~\ref{spectrum} over the
prime field. Theorem~\ref{main} gives rationality in each degree.
Determining which rational values occur at a prescribed degree is
a separate problem, for which we refer to Chen~\cite{Chen}.

An important special case is that of a hyperquadratic series, for
which $\alpha$ is a fractional linear function over $K$ of
$\alpha^{p^a}$ for some $a\ge1$. De Mathan~\cite{DM} proved
rationality in this case by studying chains of convergents. In
particular, he bounded the number of disjoint chains above a fixed
threshold~\cite[Lemmas~3 and~4]{DM}. His exponent is $\mu(\alpha)-1$.
See also Schmidt~\cite{S} and
Thakur~\cite[Theorem~6]{survey}. Over finite fields, Firicel~\cite{Fi}
used automata to bound the exponent and to compute it in specific
examples.

\subsection{Why the exceptional hyperplanes vary}
Let $s>2$ be a power of $p$. Write $\beta$ for Mahler's series
with this base and $y_j$ for its truncations, so that
\[
 \beta=\sum_{i\ge0}X^{-s^i},\qquad
 y_j=\sum_{i=0}^j X^{-s^i}=\frac{P_j}{D_j},\qquad D_j=X^{s^j}.
\]
We have $\beta^s-\beta=-X^{-1}$. If $\beta$ were rational, its
coefficients would eventually satisfy a linear recurrence, so a long
enough block of zeros would force all later coefficients to vanish.
The unbounded gaps between consecutive nonzero coefficients exclude
this. Each fraction is reduced and
\begin{equation}\label{mahintro}
 v(\beta-y_j)=s^{j+1},\qquad
 |P_j-\beta D_j|\,|D_j|=|D_j|^{2-s}.
\end{equation}
For the independent forms $Z_1-\beta Z_2$ and $Z_2$, the product in
\eqref{mahintro} is exponentially small in $\deg D_j$. As the
fractions $y_j$ are distinct, no finite union of fixed lines through
the origin contains all these vectors. Nevertheless the single identity
$y_j=\beta-(\beta^s)^{s^j}$ describes their lines. The power $s^j$
is exactly $\deg D_j$.

This example suggests the following form of a subspace theorem.
Over a field $F$ of characteristic $p$, consider a family of rows
$C(m)=(C_1(m),\ldots,C_n(m))$ given by
\begin{equation}\label{row}
 C_j(m)=\sum_{\nu=1}^{r_j} A_{j\nu} B_{j\nu}^{\,p^m},
 \qquad A_{j\nu},B_{j\nu}\in F,\qquad m\ge0 .
\end{equation}
All the factors are fixed within a family. When $C(m)\ne0$ it
defines a proper hyperplane $C(m)\xx=0$. We regard vectors $\xx$
as columns. For $\xx\in k[X]^n\setminus\{0\}$ set
$H(\xx)=\max_j\deg x_j$.

\begin{theorem}[Polynomial vectors]\label{poly}
Let $L_1,\ldots,L_n$ be linear forms in $n\ge2$ variables, linearly
independent over $\Kinf$, with coefficients in $\Kinf$ algebraic
over $K$. For every $\varepsilon>0$ there exist $\eta>0$,
a finite Galois extension $F/K$ and a finite list of families
\eqref{row} with the following properties.
\begin{enumerate}
\item Each $C(m)$ belongs to $K^n$ for every $m$ and is nonzero
for all sufficiently large $m$.
\item If $\xx\in k[X]^n$ has sufficiently large $H=H(\xx)$ and
\[
 \prod_{i=1}^n |L_i(\xx)|\le \exp(-\varepsilon H),
\]
then, for the unique integer $m$ with $p^m\le\eta H<p^{m+1}$,
one of the families satisfies $C(m)\xx=0$.
\end{enumerate}
\end{theorem}

A single list works at all sufficiently large heights. The factors
in~\eqref{row} may lie in $F$ even though their sums lie in $K$.
We may prescribe any positive power of $p$ as the base in both the
formulas and the rule selecting the index, allowing the list to
depend on that base.

In characteristic zero, Ratliff~\cite{Ra} proved a function-field
version of Schmidt's Subspace Theorem with fixed exceptional subspaces.
In positive characteristic, Wang's truncated second main
theorem~\cite{W1,W2} treats hyperplanes over the constants in general
position under a linear independence hypothesis over a field of powers.
Here we allow different systems of forms with function-field coefficients
at finitely many places. We construct a linear relation for the
exceptional points and control its coefficients as the height varies.

\subsection{Outline of the proof}
Section~\ref{construct} proves the several-place theorem.
We seek a nonzero row annihilating the point $\xx$ whose entries are
linear combinations of products $a_r a_\nu^Q$, where $Q=p^m$.
The $a_r$ and $a_\nu$ run through the same fixed basis of a space
of functions with bounded poles. We obtain a lower bound for its
dimension by taking polynomial multiples of a field basis and
counting the conditions imposed by the pole bounds. This gives
an elementary proof without Riemann--Roch.

A common shift in the local orders accounts for the projective
height of $\xx$ and leaves more unknowns than equations. We count
the local conditions before taking $Q$th powers, so the argument
also works at places with inseparable residue fields. The product
formula forces exact vanishing. A choice of minors gives a finite
list of formulas even when $k$ is infinite. Section~\ref{polyproof}
deduces Theorem~\ref{poly} by conjugation and trace.

For $n=2$ these hyperplanes are lines. In Section~\ref{planesection}
we show that a sufficiently good approximation $P/D$ satisfies
\[
 G(X,X^Q,P/D)=0,\qquad Q\asymp N,
\]
where the degrees of $G$ in its three variables are bounded independently
of the approximation. Its coefficients may vary. Section~\ref{heightsec}
proves two estimates for an irreducible factor of bidegree $(r,d)$ in
the last two variables,
\[
 N=\frac rd Q+O(\sqrt Q),\qquad E=\lambda Q+O(1),
\]
with $\lambda$ in a finite rational set. The first estimate accounts
for cancellation in a quotient of two Frobenius sums. The second is
a local calculation after translation by $\alpha$. Together they give
Theorem~\ref{main}. Section~\ref{cf} treats continued fractions and
proves Corollary~\ref{spectrum}.

\subsection{Elementary bounds}
We recall the bounds $2\le\mu(\alpha)\le [K(\alpha):K]$.
For any $n\ge1$ choose $0\ne D_*\in k[X]$ of degree at most $n$ such
that the coefficients of $X^{-1},\ldots,X^{-n}$ in $D_*\alpha$ vanish.
This imposes $n$ homogeneous linear conditions on $n+1$ coefficients.
Let $P_*$ be the polynomial part of $D_*\alpha$. Then
\[
 v(\alpha-P_*/D_*)\ge n+1+\deg D_*>2\deg D_*.
\]
Write $P/D$ for the reduced fraction equal to $P_*/D_*$.
Reduction can only lower the denominator degree. The reduced denominator
degrees tend to infinity. Indeed two distinct fractions of denominator
degrees at most $B$ have difference of order at most $2B$, by writing
the difference over their common product denominator. A subsequence
of bounded denominator degrees converging to $\alpha$ would therefore
be eventually constant, contradicting irrationality.

For the other bound take a polynomial $f\in k[X][Y]$ obtained from a
minimal polynomial of $\alpha$ by clearing denominators. Write
$e=\deg_Y f$. Then $D^e f(P/D)$ is a nonzero polynomial in $X$, so
$v(f(P/D))\le eN$. Factor $f(Y)=(Y-\alpha)g(Y)$ over $\Kinf$.
When $E\ge0$, the order of $P/D$ is bounded below by
$\min(0,v(\alpha))$, hence $v(g(P/D))$ is bounded below by a
constant depending only on $f,\alpha$. Thus $E\le eN+O(1)$.
In particular $\mu(\alpha)$ is finite. For $\beta$ the equation
of degree $s$ gives $\mu(\beta)\le s$, and~\eqref{mahintro} gives
the reverse inequality.

\section{A subspace theorem at several places}\label{construct}

\subsection{Places and heights}\label{places}
Let $\kappa$ be any field of characteristic $p>0$. We work with a
function field $F$ of one variable over $\kappa$. We assume that
$\kappa$ is the full constant field, meaning that every element of
$F$ algebraic over $\kappa$ belongs to $\kappa$. We also assume that
$F$ admits a \emph{separating variable} $t_0$, an element transcendental
over $\kappa$ for which $F/\kappa(t_0)$ is finite and separable.

A place $w$ of $F$ is given by a nontrivial discrete valuation $v_w$
trivial on $\kappa^\times$. We normalize it by $v_w(F^\times)=\ZZ$
and put $v_w(0)=+\infty$. Write
\[
  \OO_w=\{f\in F:v_w(f)\ge0\},\qquad
  \mm_w=\{f\in F:v_w(f)>0\}
\]
for its valuation ring and maximal ideal. An element of $\OO_w$ is
called integral at $w$. Its residue is its class in the residue field
$\kappa(w)=\OO_w/\mm_w$. Put $d_w=[\kappa(w):\kappa]$.
For example, in $\kappa(t_0)$ the residue of a polynomial at the
place defined by an irreducible polynomial $g$ is its remainder
modulo $g$, viewed in $\kappa[t_0]/(g)$. At infinity the residue of
an integral function is the constant term of its Laurent expansion
in $t_0^{-1}$.

A divisor $D=\sum_w D_w[w]$ is a finite formal sum with integer
coefficients. Its degree is $\deg D=\sum_w d_wD_w$. We say that
$D$ is effective, and write $D\ge0$, if every $D_w\ge0$.
For $f\in F^\times$ the pole divisor is
$(f)_\infty=\sum_w\max\{0,-v_w(f)\}[w]$.
We use two degree identities. For every $f\in F^\times$ and every
separating variable $t$ one has
\begin{equation}\label{prod}
 \sum_w d_w v_w(f)=0,\qquad
 \deg (t)_\infty=[F:\kappa(t)].
\end{equation}
Section~\ref{degreefacts} proves both identities, including the
finiteness of the residue degrees and of the support of the sums.
The first identity is the product formula.

Fix $n\ge2$ and a nonempty finite set $S$ of places. For $w\in S$
fix a matrix $L_w\in\operatorname{GL}_n(F)$ with rows $L_{wi}$,
$1\le i\le n$. For $\xx\in F^n\setminus\{0\}$ define
\begin{align}
 m_w&=\min_j v_w(x_j), & h&=-\sum_w d_w m_w,\label{projectiveheight}\\
 \delta_{wi}&=v_w(L_{wi}\xx)-m_w, &
 \MS(\xx)&=\sum_{w\in S}d_w\sum_{i=1}^n\delta_{wi}.\label{local}
\end{align}
Here $h$ is the projective height. Comparison with a nonzero
coordinate gives $h\ge0$ by~\eqref{prod}. Multiplying $\xx$ by
$f\in F^\times$ adds $v_w(f)$ to each $m_w$ and to each finite
form order. Thus $h$ and the differences $\delta_{wi}$ are
unchanged. We allow $\MS(\xx)=+\infty$.

\begin{theorem}[Several places]\label{global}
For every $\varepsilon>0$ there exist $\eta>0$ and a finite list
of families~\eqref{row} over $F$, each nonzero for every sufficiently
large $m$, with the following property. For every sufficiently large
real $T$ and every $\xx$ satisfying
\begin{equation}\label{hyp}
                 h\le T,\qquad \MS(\xx)\ge nh+\varepsilon T ,
\end{equation}
one of the listed rows satisfies $C(m)\xx=0$ at the unique integer
$m$ with $p^m\le\eta T<p^{m+1}$.
\end{theorem}

For $T=h$, the hypothesis becomes $\MS(\xx)\ge(n+\varepsilon)h$.
The freedom to take $T>h$ will allow us to select the index using
the original polynomial degree even in the presence of a common
factor.

To see why $nh$ occurs, consider the cost of forcing $C\xx$ to vanish.
The coordinates of $\xx$ contribute $-h$ to the sum of the local
lower bounds for its order. We compensate for $h$ by increasing the
required order of each of the $n$ summands at every place in $S$.
This costs $nh$ in total, up to rounding. Section~\ref{shiftsec}
makes this calculation precise.

\newpage
\subsection{The two degree identities}\label{degreefacts}
We give the argument over the original constant field so the role
of the residue degrees is explicit. Fix a separating variable $t$,
put $K_0=\kappa(t)$ and write $d=[F:K_0]$.
The places of $K_0$ are the irreducible monic polynomials in
$\kappa[t]$ and the place at infinity. Indeed, if $t$ has negative
order, the leading term of a polynomial determines its order.
Otherwise the valuation is nonnegative on $\kappa[t]$, and the
polynomials of positive order form a nonzero prime ideal. Its
monic generator determines the valuation by factorization.

\step{Places above a given place}
Let $u$ be a place of $K_0$ with valuation ring $A$, uniformizer
$\pi$ (an element of order one) and residue field $\kappa(u)$.
Write $B$ for the integral closure of $A$ in $F$. It is a free
$A$-module of rank $d$. To see this, choose a $K_0$-basis
$u_1,\ldots,u_d$ of $F$ contained in $B$. Such a basis is obtained
by multiplying each member of any basis by a common denominator
of the coefficients of its monic minimal polynomial.
For $z\in B$, the traces $\Tr_{F/K_0}(zu_i)$ are integral over $A$
and belong to $K_0$, hence lie in $A$. The trace pairing is
nondegenerate by separability~\cite[Tag 0BIL]{Stacks}. Thus $B$ lies
in the free $A$-module spanned by the trace-dual basis and contains
the span of the original basis. The assertion follows since $A$
is a principal ideal domain.

The ring $B$ is a one-dimensional Noetherian integrally closed
domain, since it is finite and integral over $A$ and is integrally
closed in $F$. Its localizations at maximal ideals are discrete
valuation rings~\cite[Tag 00PD]{Stacks}. Every maximal ideal of $B$
lies over $\pi A$, and there are only finitely many of them since
$B/\pi B$ is finite-dimensional over $\kappa(u)$. Their residue
fields are finite extensions of $\kappa(u)$.

These localizations give precisely the places $w$ above $u$, written
$w\mid u$. Indeed, a nontrivial valuation of $F$ restricts nontrivially
to $K_0$. Otherwise, in a minimal equation of an element of nonzero
order, either the leading term or the constant term would have
strictly smallest order. If the restriction corresponds to $u$,
then $\OO_w$ contains $B$, since $\OO_w$ is integrally closed.
It contains $B_{\mathfrak p}$ for $\mathfrak p=\mm_w\cap B$, which
lies over $\pi A$. A uniformizer of $B_{\mathfrak p}$ has positive
order at $w$ and its units have order zero. Writing elements of
$F^\times$ as powers of this uniformizer times units gives
$\OO_w=B_{\mathfrak p}$. In particular $d_w$ is finite.

\step{Local calculation of the norm}
For $0\ne f\in B$ write $\mathrm N(f)=\mathrm N_{F/K_0}(f)$.
It is the determinant of multiplication by $f$ on the free
$A$-module $B$. The Smith normal form over $A$ has diagonal entries
$\pi^{a_i}$ up to units, with $a_i\ge0$. Since $A/\pi^{a_i}A$ has
$a_i$ successive quotients isomorphic to $\kappa(u)$, we obtain
\[
 \dim_\kappa B/fB=[\kappa(u):\kappa]\sum_i a_i
                  =[\kappa(u):\kappa]v_u(\mathrm N(f)).
\]
On the other hand, the finite-dimensional $\kappa$-algebra $B/fB$
is the direct sum of its local factors at the maximal ideals
containing $f$, by the Chinese remainder theorem. The factor at
$w$ is $\OO_w/f\OO_w$, with $v_w(f)$ successive quotients
isomorphic to $\kappa(w)$, obtained by filtering by powers of
$\mm_w$. Comparing the two dimensions gives
\begin{equation}\label{normeq}
 [\kappa(u):\kappa]v_u(\mathrm N(f))
       =\sum_{w\mid u}d_w v_w(f).
\end{equation}
This holds for every $f\in F^\times$ by taking quotients.
Only finitely many $w$ contribute globally, since $f$ and $f^{-1}$
are integral outside the poles of the coefficients of their monic
equations over $K_0$.

Summing~\eqref{normeq} over $u$ gives the product formula. Indeed
the sum on the left vanishes by factorization of the numerator and
denominator of $\mathrm N(f)$ in $\kappa[t]$ and the definition of
the order at infinity. For $u=\infty$ and $f=1/t$ the residue field
downstairs is $\kappa$ and $\mathrm N(f)=t^{-d}$. The places above
$\infty$ are precisely the poles of $t$, so~\eqref{normeq} gives
$\sum_{w\mid\infty}d_w(-v_w(t))=d$. This proves~\eqref{prod}.

\subsection{Functions with bounded poles}\label{poles}
For an effective divisor $D$ write
\[
 \PoleSpace(D)=\{f\in F:v_w(f)\ge-D_w\text{ for every }w\},
 \qquad \ell(D)=\dim_\kappa\PoleSpace(D).
\]
We first show that $\PoleSpace(0)=\kappa$. If $f$ is integral everywhere,
choose a place $w$ and let $G\in\kappa[Z]$ be the minimal polynomial
of the residue of $f$ at $w$. Then $G(f)$ is integral everywhere
and has positive order at $w$. The product formula forces $G(f)=0$.
The full constant field assumption now gives $f\in\kappa$.

For a uniformizer $\pi_w$ and $a\in\ZZ$, write
$\mm_w^a=\pi_w^a\OO_w=\{f\in F:v_w(f)\ge a\}$, allowing negative
exponents. For $a\le b$ we have
\begin{equation}\label{localdim}
 \dim_\kappa(\mm_w^a/\mm_w^b)=(b-a)d_w .
\end{equation}
Indeed, for each $a\le j<b$, multiplication by $\pi_w^{-j}$ followed
by reduction modulo $\mm_w$ identifies
$\mm_w^j/\mm_w^{j+1}$ with $\kappa(w)$ as a $\kappa$-vector space.

If $D,E$ are effective, recording the local classes at the places
with $E_w>0$ gives an injection
\[
 \PoleSpace(D+E)/\PoleSpace(D)\ \longrightarrow\
 \bigoplus_{E_w>0}\mm_w^{-D_w-E_w}/\mm_w^{-D_w}.
\]
Indeed, all classes vanish precisely when the original bounds hold.
Taking $D=0$ gives finite dimensionality since $\ell(0)=1$.
Thus~\eqref{localdim} yields
\begin{equation}\label{cost}
 0\le \ell(D+E)-\ell(D)\le\deg E,\qquad \ell(D)\le1+\deg D .
\end{equation}

Set $S_0=\sum_{w\in S}[w]$ and $s=\deg S_0=\sum_{w\in S}d_w$.
The coefficient of $J$ in the following lower bound is crucial.
It will cancel the leading term in the number of linear conditions.

\begin{lemma}[Functions with prescribed pole bounds]\label{polelemma}
There exists a constant $c_0\ge0$, depending only on $F/\kappa$
and $S$, such that for every integer $J\ge1$,
\begin{equation}\label{polebound}
                   \ell(JS_0)\ge Js-c_0 .
\end{equation}
\end{lemma}
\begin{proof}
We first choose a separating variable $t$ having a pole at every
place in $S$. At each $w\in S$ where $t_0$ is integral, take the
minimal polynomial of its residue over $\kappa$. Let $G$ be the
product of the distinct polynomials so obtained, with empty
product $1$. Put
\[
                     t=t_0+\frac{1}{G(t_0)^p}.
\]
At a pole of $t_0$ the second summand is integral. At every
remaining place in $S$ the denominator has positive order, so the
second summand has a pole and the first is integral.
Thus $t$ has all the required poles and is transcendental over
$\kappa$. The polynomial $(Z-t)G(Z)^p+1\in\kappa(t)[Z]$ vanishes
at $t_0$, where its derivative $G(Z)^p$ is nonzero. Hence
$\kappa(t_0)/\kappa(t)$ is finite separable, and so is
$F/\kappa(t)$ by transitivity.

Write $P=(t)_\infty$ and $d=[F:\kappa(t)]$. We have $P\ge S_0$
and $\deg P=d$ by~\eqref{prod}. Choose a $\kappa(t)$-basis
$u_1,\ldots,u_d$ of $F$ and an effective divisor $A$ bounding all
their poles. For each $J\ge1$ the $dJ$ elements
\[
                 u_i t^a,\qquad 1\le i\le d,\quad 0\le a<J,
\]
lie in $\PoleSpace(JP+A)$ and are linearly independent over $\kappa$.
Indeed, in any relation the coefficient of each $u_i$ must vanish
in $\kappa(t)$, hence as a polynomial since $t$ is transcendental.
Since $JP+A-JS_0$ is effective, applying~\eqref{cost} gives
\[
 \ell(JS_0)\ge\ell(JP+A)-\deg(JP+A-JS_0)
       \ge dJ-J(d-s)-\deg A=Js-\deg A .
\]
Thus $c_0=\deg A$ works simultaneously for every $J$.
\end{proof}

\subsection{Independence and vanishing under Frobenius}\label{indep}
For a field $E$ of characteristic $p$ we write $E^{p^m}$ for the
subfield of $p^m$th powers. We first record a linear algebra fact.
If $E_0\supseteq E_1\supseteq\cdots$ are subfields of an ambient field
and $D=\bigcap_m E_m$, a finite $D$-independent list is independent
over $E_m$ for all large $m$. Indeed, its ranks are nondecreasing
and eventually constant. Once the rank stabilizes, choose a maximal
independent sublist. It remains independent over every subsequent
field, and the rank equality means it still spans the list. Express
any omitted member in this basis. Uniqueness of the coordinates over
the first of these fields forces the same coordinates to lie in all
subsequent fields, hence in $D$. This contradicts independence over
$D$, so the sublist was the whole list.

\begin{lemma}\label{inj}
Let the lists $a_1,\ldots,a_M$ and $b_1,\ldots,b_R$ each be linearly independent
over $\kappa$ in $F$. For all sufficiently large $Q=p^m$, the $MR$
products $a_r b_\nu^Q$ are independent over $\kappa$. The threshold
may be chosen using the list of $a_r$ alone.
\end{lemma}
\begin{proof}
Put $t=t_0$, $d=[F:\kappa(t)]$ and $E_Q=\kappa F^Q$, the field
generated by $\kappa$ and $F^Q$. The distinction between $E_Q$
and $F^Q$ matters when $\kappa$ is imperfect.

\step{The degree over the field of powers}
We have $F=E_Q(t)$. Indeed $F/E_Q(t)$ is purely inseparable since
every $Q$th power belongs to $E_Q$, and separable since $F$ is
separable over $\kappa(t)$. As $t^Q\in E_Q$, this gives $[F:E_Q]\le Q$.

Choose a $\kappa(t)$-basis $u_1,\ldots,u_d$ of $F$. The
$\kappa(t^Q)$-span of the $u_i^Q$ is contained in $E_Q$ and
contains $F^Q$, as one sees by raising basis expansions to the
$Q$th power. It is closed under multiplication by the same argument
applied to the products $u_i u_j$. Since it contains $1$ and is a
finite-dimensional domain over a field, it is a field. In fact,
multiplication by a nonzero element is injective and hence surjective.
The span therefore equals $E_Q$. Now $[\kappa(t):\kappa(t^Q)]=Q$,
as the powers $1,t,\ldots,t^{Q-1}$ are independent over $\kappa(t^Q)$
by separation of exponents modulo $Q$. Consequently
\[
 dQ=[F:\kappa(t^Q)]=[F:E_Q]\,[E_Q:\kappa(t^Q)]\le Qd.
\]
Both bounds are equalities. Thus $[F:E_Q]=Q$ and the $u_i^Q$
form a basis of $E_Q$ over $\kappa(t^Q)$.

\step{Independence of the two factors}
The fields $E_{p^m}$ decrease with $m$ and have intersection
$\kappa$. Indeed, if $z$ in the intersection were transcendental
over $\kappa$, the extension $F/\kappa(z)$ would be finite since
$F$ is finitely generated of transcendence degree one. But
$[F:\kappa(z)]\ge[F:E_Q]=Q$ for every $Q=p^m$. The full constant
field hypothesis excludes any other elements of the intersection.
By the decreasing-field argument the $a_r$ are independent over
$E_Q$ for all sufficiently large $Q$.

The $b_\nu^Q$ are independent over $\kappa$ for every $Q$.
To see this, multiply all $b_\nu$ by a common nonzero polynomial
in $t$ so their expansions in the $u_i$ have polynomial coefficients.
The resulting elements are $\kappa$-linear combinations of a finite
list of distinct $t^j u_i$. Their coordinate matrix has a nonzero
minor of size $R$. The list $(t^Q)^j u_i^Q$ is still independent
over $\kappa$ by the basis assertion above. The corresponding minor
after taking powers is the $Q$th power of the original minor, hence
is nonzero. Dividing by the common factor raised to $Q$ proves
the claim.

Finally, in a relation $\sum_{r,\nu}z_{r\nu}a_rb_\nu^Q=0$ with
$z_{r\nu}\in\kappa$, each coefficient $\sum_\nu z_{r\nu}b_\nu^Q$
of $a_r$ lies in $E_Q$. For large $Q$ all these coefficients vanish,
and then $z_{r\nu}=0$ for every $r,\nu$. Only the first list affects
the threshold. In particular we may use the same basis twice.
\end{proof}

The vanishing of a sum of the form~\eqref{row} can depend on the index.
For instance, if $\omega\in\F_4\setminus\F_2$, then
$\omega^{2^m}-\omega$ vanishes precisely at the even indices. The
next lemma allows us to retain the original base $p$.

\begin{lemma}[Removing zero rows]\label{patch}
Take a finite list of rows~\eqref{row} over any characteristic-$p$
field $F$. One may modify them, still in the form~\eqref{row}, so that
for all sufficiently large $m$ they are nonzero and every row that was
nonzero at $m$ is unchanged at $m$. If the row values lie in a subfield
$K$ for every $m$, the modified row values do also.
\end{lemma}
\begin{proof}
Let $E\subset F$ be generated over $\F_p$ by all the fixed factors.
Its elements algebraic over $\F_p$ form a finite field $\F_{p^f}$.
Indeed $E$ is finite over a rational field on a transcendence basis.
If $E$ has degree $D$ over this rational field, any finite subfield
of $E$ has degree at most $D$ over $\F_p$, since adjoining constants
to a rational field preserves their degree. Every element algebraic
over $\F_p$ thus belongs to the field of roots of
$T^{p^{D!}}-T$ in an algebraic closure.

Write $q=p^f$. Then $\bigcap_{\ell\ge0}E^{q^\ell}=\F_q$.
To prove this, extend any $z\in E$ transcendental over $\F_q$ to a
transcendence basis $z,t_2,\ldots,t_b$ of $E/\F_q$. The polynomial
$Y^{q^\ell}-z$ is Eisenstein at $z$ over $\F_q(t_2,\ldots,t_b)[z]$.
If $z\in E^{q^\ell}$ for all $\ell$, the finite extension
$E/\F_q(z,t_2,\ldots,t_b)$ would contain elements of unbounded
degree. This is impossible. Conversely, every $q^\ell$th power
map fixes $\F_q$.

For $m=f\ell+i$, $0\le i<f$, a coordinate becomes a sum of
$A_\nu(B_\nu^{p^i})^{q^\ell}$. Take an $\F_q$-basis $(a_s)$ of
the span of its left factors and write
$A_\nu=\sum_s c_{s\nu}a_s$. Since $q^\ell$ fixes $\F_q$, we obtain
\[
 \sum_\nu A_\nu B_\nu^{p^m}
 =\sum_s a_s b_s^{q^\ell},\qquad
 b_s=\sum_\nu c_{s\nu} B_\nu^{p^i}.
\]
If every $b_s$ vanishes, this coordinate vanishes throughout the
progression. Otherwise it is eventually nonzero, by the decreasing-field
argument applied to $E^{q^\ell}$. The same dichotomy holds for the row.

To retain the original $p$-powers choose $\omega$ generating
$\F_q/\F_p$. For $0\le i<f$ set
\[
 e_i(m)=1-\big(\omega^{p^m}-\omega^{p^i}\big)^{q-1}.
\]
It equals $1$ for $m\equiv i\pmod f$ and $0$ otherwise. For a given
row let $e$ be the sum of the $e_i$ on its eventually nonzero
progressions. Use the row
\[
 e(m)C(m)+(1-e(m))(1,0,\ldots,0).
\]
Finite sums of $A B^{p^m}$ form a ring and contain constants, so the
modified row has the required form with factors in $F$. Since the
indicators take only the values $0,1$, the assertion about $K$ follows.
\end{proof}

\subsection{A linear algebra observation}\label{minorssec}
We record the elementary choice of a solution that will be used twice.
Let $\mathcal A$ be a matrix over a field with more columns than its
rank $r$. If $r>0$, choose a nonsingular $r\times r$ minor and append
one further column on its $r$ rows. Call the resulting matrix $B$.
On the chosen columns put
\[
 z_j=(-1)^j\det B_{\widehat j},\qquad 1\le j\le r+1,
\]
where $B_{\widehat j}$ is obtained by deleting the $j$th column.
Set the remaining coordinates to zero. The entry corresponding to the
extra column is nonzero. Expansion of a determinant with a repeated
row shows that $B$ kills the vector on these coordinates. The chosen rows of
$\mathcal A$ span its row space. Thus $\mathcal A z=0$. In rank zero
use a coordinate vector.

For matrices of bounded size this construction uses only finitely many
polynomial expressions in the entries. In particular it preserves the
form~\eqref{row}, since these sums are closed under addition and
multiplication. If instead the entries lie in $k[X]$ and have degree
at most $L$, the solution has polynomial coordinates of degree at
most $rL$.

\subsection{The common shift}\label{shiftsec}
We now prove Theorem~\ref{global}. If $L_{wi}\xx=0$ for some $w,i$,
the fixed nonzero row $L_{wi}$ works at every index. We include all
these rows in the list, using right factors $1$ in~\eqref{row}.
Suppose from now on that all form values are nonzero.

\step{Bounds on the local orders}
Fix one of the given rows $L=(\ell_1,\ldots,\ell_n)$ and consider
this same row at every place $u$ of $F$. Put
\[
 c_u(L)=\max\{0,-\min_j v_u(\ell_j)\},\qquad
 c(L)=\sum_u d_uc_u(L).
\]
Only finitely many $c_u(L)$ are nonzero. We have
$v_u(L\xx)-m_u\ge-c_u(L)$ and, by~\eqref{prod},
$\sum_u d_u(v_u(L\xx)-m_u)=h$. Isolating the term at $w$ and using
the lower bounds at all other places gives
\[
 -c_w(L)\le v_w(L\xx)-m_w\le (h+c(L))/d_w .
\]
Taking $c$ to be the maximum of $c(L)$ over the prescribed rows yields
\begin{equation}\label{orders}
                   -c\le\delta_{wi}\le h+c .
\end{equation}

\step{A fixed space of coefficients}
Choose an effective divisor $E_0$ bounding the poles of all entries
of all the inverse matrices $L_w^{-1}$ and put $e=\deg E_0$.
Take $c_0$ from Lemma~\ref{polelemma}. Choose a positive integer
$U_0$ and define $\eta$ and $J$ by the following conditions.
\begin{equation}\label{choice}
      \varepsilon U_0>n(3s+c_0+e),\qquad
      \eta=1/U_0,\qquad J=pU_0+1 .
\end{equation}
Set $D=JS_0+E_0$ and choose bases
\[
 a_1,\ldots,a_M\ \text{of }\PoleSpace(JS_0),\qquad
 a'_1,\ldots,a'_{M'}\ \text{of }\PoleSpace(D)
\]
over $\kappa$. By~\eqref{cost} and~\eqref{polebound},
\begin{equation}\label{dims}
        M\ge Js-c_0,\qquad 1\le M\le M'\le M+e .
\end{equation}
In the products $a_r a_\nu^Q$ we use the first basis for both
factors. The larger space is needed only to express products of
an $a_r$ with entries of $L_w^{-1}$. Its dimension exceeds $M$ by
at most the fixed integer $e$, regardless of $J$. This bound will
control the cost of the local equations. All these choices are
independent of $T$ and $\xx$.

\step{Shifting every order by the same integer}
For $T$ sufficiently large, take $Q=p^m$ with
\begin{equation}\label{scale}
        Q\le\eta T<pQ,\qquad U_0\le T/Q<pU_0 .
\end{equation}
In particular $Q\to\infty$ with $T$. For a point satisfying
\eqref{hyp} put
\begin{equation}\label{shift}
 b=\left\lceil\frac{h}{Qs}\right\rceil,\qquad
 t_{wi}=\left\lfloor\frac{\delta_{wi}}Q\right\rfloor-b,\qquad
 P_*=\sum_{w\in S}d_w\sum_i t_{wi}.
\end{equation}
There are $ns$ terms counted with their weights. The floors cost
at most $ns$ in total, even for negative $\delta_{wi}$. Since
$nsb\le nh/Q+ns$, we have
\begin{equation}\label{gain}
 P_*\ge\frac{\MS(\xx)}Q-ns-nsb
     \ge\frac{\MS(\xx)-nh}Q-2ns
     \ge\varepsilon U_0-2ns .
\end{equation}
For $Q>c$, \eqref{orders} and $h\le T$ give
\[
 -1\le\left\lfloor\delta_{wi}/Q\right\rfloor\le pU_0,
 \qquad 0\le b\le pU_0 .
\]
Hence $-J\le t_{wi}\le J-1$. In particular the arrays
$(t_{wi})$ range over a finite set.

We seek a nonzero row $C$ satisfying
\begin{align}
 v_w((CL_w^{-1})_i)&\ge Q(1-t_{wi})-D_w
           &&(w\in S,\ 1\le i\le n),\label{target}\\
 v_w(C_j)&\ge-D_w &&(w\notin S,\ 1\le j\le n).\label{away}
\end{align}
To see the role of the shift, write $C\xx=(CL_w^{-1})(L_w\xx)$.
At $w\in S$, each summand would have order at least
\[
 Q(1-t_{wi})-D_w+m_w+\delta_{wi}
       \ge m_w+Q(1+b)-D_w .
\]
Outside $S$ the lower bound is $m_w-D_w$. Thus if $C\xx\ne0$,
the product formula would give
\begin{equation}\label{contradiction}
 0=\sum_w d_w v_w(C\xx)\ge -h+Qs(1+b)-\deg D
                          \ge Qs-\deg D .
\end{equation}
Here $Qsb\ge h$ cancels the contribution of the height. The extra
$1$ in~\eqref{target} makes the last bound positive for
$Q>\deg D/s$, forcing $C\xx=0$.

\subsection{Construction of the row}\label{linsec}
We look for $C$ with coordinates
\begin{equation}\label{candidate}
 C_j=\sum_{r=1}^M\sum_{\nu=1}^M z_{jr\nu}a_r a_\nu^Q,
                 \qquad z_{jr\nu}\in\kappa .
\end{equation}
There are $nM^2$ unknowns. For sufficiently large $Q$,
Lemma~\ref{inj} applied to the same basis twice shows that any
nonzero array defines a nonzero row. Since the $a_r$ are integral
outside $S$, condition~\eqref{away} is automatic.

Fix $w\in S$ and $1\le i\le n$. By the definition of $D$ we can write
\[
 a_r(L_w^{-1})_{ji}=\sum_{\lambda=1}^{M'}
                  \gamma^{wi}_{\lambda rj}a'_\lambda,
 \qquad \gamma^{wi}_{\lambda rj}\in\kappa .
\]
It follows that
\begin{equation}\label{expansion}
 (CL_w^{-1})_i=\sum_{\lambda=1}^{M'} a'_\lambda G_{wi\lambda},
 \qquad G_{wi\lambda}=
       \sum_{j,r,\nu}\gamma^{wi}_{\lambda rj}z_{jr\nu} a_\nu^Q .
\end{equation}
As $v_w(a'_\lambda)\ge-D_w$, it suffices to make the order of
each $G_{wi\lambda}$ at least $Q(1-t_{wi})$.

\step{Local linear equations}
Put $t'=t_{wi}$. Each $a_\nu$ lies in $\mm_w^{-J}$. Choose lifts
$u_1,\ldots,u_f$ of a $\kappa$-basis of the quotient
\begin{equation}\label{jet}
       \mm_w^{-J}/\mm_w^{1-t'},\qquad f=d_w(J+1-t').
\end{equation}
Here $1-t'>-J$ by the choice of $J$. Suppressing the indices $w,i$,
write
\[
 a_\nu=\sum_{\rho=1}^f \beta_{\rho\nu}u_\rho+r_\nu,
 \qquad\beta_{\rho\nu}\in\kappa,\qquad v_w(r_\nu)\ge1-t'.
\]
Thus $a_\nu^Q=\sum_\rho\beta_{\rho\nu}^Q u_\rho^Q+r_\nu^Q$.
For each $\lambda$ impose the $f$ equations
\begin{equation}\label{linear}
 \sum_{j,r,\nu}\gamma^{wi}_{\lambda rj}\beta_{\rho\nu}^Q
 z_{jr\nu}=0\qquad(1\le\rho\le f).
\end{equation}
They are homogeneous and linear over $\kappa$. They cancel all
terms with $u_\rho^Q$ in~\eqref{expansion}, leaving
\[
 G_{wi\lambda}=\sum_{j,r,\nu}
        \gamma^{wi}_{\lambda rj}z_{jr\nu}r_\nu^Q,\qquad
 v_w(G_{wi\lambda})\ge Q(1-t').
\]
This proves~\eqref{target}. We have counted conditions in the
quotient~\eqref{jet} before taking powers. We need neither a field
of representatives for $\kappa(w)$ nor independence of the $u_\rho^Q$
in a quotient after applying Frobenius.

\step{Counting the conditions}
For each $\lambda$, summing the dimensions in~\eqref{jet} over
$w,i$ gives $ns(J+1)-P_*$. Thus the number of unknowns minus
the number of equations is
\[
           \Delta=nM^2-M'\big(ns(J+1)-P_*\big).
\]
To compare the two terms, divide by $M'$. By~\eqref{dims},
\[
 \frac{M^2}{M'}=M-\frac{M}{M'}(M'-M)
        \ge M-e\ge Js-c_0-e .
\]
Thus the loss from the larger space is at most $e$ in this ratio.
Using~\eqref{gain} gives
\begin{align*}
 \frac{\Delta}{M'}
 &\ge n(Js-c_0-e)-ns(J+1)+\varepsilon U_0-2ns\\
 &=\varepsilon U_0-n(3s+c_0+e)>0
\end{align*}
by~\eqref{choice}. The two terms $nJs$ have cancelled. This is
why the fixed error $c_0$ in Lemma~\ref{polelemma} suffices.
Therefore a nonzero solution exists. The argument
does not require independence of the local conditions. For large
$T$ the corresponding row is nonzero and annihilates $\xx$
by~\eqref{contradiction}.

\step{One finite list for all points}
For each possible array $(t_{wi})$ fix all the lifts and coordinates
in~\eqref{jet} once. The combined system~\eqref{linear} then has
fixed size and entries $\gamma\beta^{p^m}$ with fixed
$\gamma,\beta\in\kappa$. Its rank can vary with $m$. For each
array enumerate every possible rank less than $nM^2$, every pivot
minor of that size and every choice of an additional column in
Section~\ref{minorssec}. At a given $T$ and $\xx$, the prescribed
$Q$ and the point determine the array. For this array some choice
of minors gives a nonzero solution, since $\Delta>0$.

The signed minors are sums of terms $\gamma'\mu^{p^m}$ with fixed
factors in $\kappa$. In~\eqref{candidate} each such term contributes
$(\gamma'a_r)(\mu a_\nu)^{p^m}$. We have thus obtained a finite
list of families~\eqref{row}. The thresholds $Q>c$ and $Qs>\deg D$
and the threshold of Lemma~\ref{inj} all depend only on the fixed
data. Apply Lemma~\ref{patch} to the entire list. Every selected
nonzero value is retained at large indices, and all rows are
eventually nonzero. Since $Q>T/(pU_0)$, one lower bound on $T$
suffices for all points. This proves Theorem~\ref{global}.
\hfill$\square$

\begin{remark}[An inseparable residue field]
Let $\kappa=\F_p(z)$, $F=\kappa(X)$ and take the place defined by
$X^p-z$, irreducible by Eisenstein at $z$. Its residue field has
degree $p$, with basis represented by $1,X,\ldots,X^{p-1}$.
Their $p$th powers reduce to $1,z,\ldots,z^{p-1}$, all in $\kappa$.
Even the completion cannot contain a root $y$ of $y^p=z$, since
then $p\,v_w(X-y)=v_w(X^p-z)=1$. Formula~\eqref{jet} counts
$p$ scalar conditions per order at this place.
\end{remark}

\section{Polynomial vectors over an arbitrary field}\label{polyproof}

We return to $K=k(X)$ and $\Kinf=k((X^{-1}))$. In applying
Theorem~\ref{global} the full constant field of the chosen function
field can be larger than $k$. We keep the notation $\kappa$ for
that constant field.

\begin{lemma}\label{separable}
Every $\alpha\in\Kinf$ algebraic over $K$ is separable over $K$.
\end{lemma}
\begin{proof}
If the minimal polynomial were inseparable, its derivative would
vanish. It would have only powers divisible by $p$. Clearing
denominators would give
$\sum_i c_i(X)\alpha^{pi}=0$ with $c_i\in k[X]$. Choose a basis
$(e_a)$ over $k^p$ of the span of the finitely many scalar
coefficients of the $c_i$. Group the exponents of $X$ modulo $p$
and take $p$th roots of the coordinates in $k^p$. This gives
\[
 c_i(X)=\sum_{a,\,0\le r<p}e_aX^r c_{iar}(X)^p,\qquad
 c_{iar}(X)\in k[X].
\]
Substitution gives
\[
  \sum_{a,r}e_aX^r\Big(\sum_i c_{iar}(X)\alpha^i\Big)^p=0 .
\]
The exponents for different $r$ are disjoint modulo $p$.
Comparing Laurent coefficients and using independence of the $e_a$
over $k^p$ gives $\sum_i c_{iar}(X)\alpha^i=0$ for each $a,r$.
At least one of these polynomials is nonzero, and its degree in
the unknown is at most the original degree divided by $p$. This
contradicts minimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{poly}]
\step{The constants and the places above infinity}
Let $F_0\subset\Kinf$ be generated over $K$ by the coefficients
of the forms. By Lemma~\ref{separable}, its Galois closure $F/K$
is finite. Let $\kappa$ be the algebraic closure of $k$ in $F$.
For any finite extension $k'/k$ contained in $\kappa$,
\[
 [k':k]=[k'(X):k(X)]\le [F:K].
\]
An extension of maximal degree contains all the others by taking
composita. Hence $\kappa/k$ is finite. Since $F/\kappa(X)$ is
finite separable, $X$ is a separating variable and we may use
Theorem~\ref{global} over $\kappa$.

Let $S$ be the set of places of $F$ above the place at infinity
of $K$. Every valuation trivial on $k$ is trivial on its algebraic
extension $\kappa$, so these are precisely the poles of $X$.
With degrees measured over $\kappa$, put
\[
 e_w=-v_w(X)>0\quad(w\in S),\qquad
 d=\sum_{w\in S}d_we_w=[F:\kappa(X)] .
\]
The last equality is the pole degree formula~\eqref{prod}.
The Laurent order $v$ on $F_0$ has value group $\ZZ$ since $v(X)=-1$.
Choose a place $w_*$ of $F$ extending it, by taking a prime over
the maximal ideal of the valuation ring in its integral closure in
$F$. The restriction of $v_{w_*}$ to $F_0$ is $e_{w_*}v$, as seen
by evaluating at $X$.

\step{Conjugating the forms}
The group $\Gal(F/K)$ acts transitively on $S$. To verify this,
let $A$ be the valuation ring of $K$ at infinity and $B$ its
integral closure in $F$. If there were several orbits of maximal
ideals, the Chinese remainder theorem would give $b\in B$ with
residue $0$ on one orbit and $1$ on the others. All conjugates of
$b$ have the same residues. Their product in $B\cap K=A$ would
reduce to both $0$ and $1$ modulo the maximal ideal of $A$,
a contradiction.

For $w\in S$ choose $\sigma_w\in\Gal(F/K)$ carrying $w_*$ to $w$.
Thus $v_w(\sigma_w z)=v_{w_*}(z)$ for $z\in F$ and $e_w=e_{w_*}$.
Use the rows $L_{wi}=\sigma_w(L_i)$ at $w$. Independence over
$\Kinf$ makes the coefficient determinant a nonzero element of
$F_0$, so its image under $\sigma_w$ is nonzero. Since
$\xx\in k[X]^n$ is fixed by $\sigma_w$, we obtain
\begin{equation}\label{conjugate}
 v_w(L_{wi}\xx)=v_{w_*}(L_i\xx)=e_wv(L_i\xx).
\end{equation}

\step{Choosing the height parameter}
Write $H=H(\xx)$. For $w\in S$ a nonzero polynomial of degree $a$
has order $-ae_w$, since its leading term has strictly smallest
order. Away from $S$ all polynomials are integral. Hence
\[
 m_w=-e_wH\ (w\in S),\qquad m_w\ge0\ (w\notin S),\qquad h\le dH .
\]
The product inequality in Theorem~\ref{poly} means
$\sum_i v(L_i\xx)\ge\varepsilon H$. By~\eqref{conjugate},
\begin{align*}
 \MS(\xx)&=\sum_{w\in S}d_we_w\left(nH+\sum_i v(L_i\xx)\right)\\
         &=d\left(nH+\sum_i v(L_i\xx)\right)
           \ge ndH+\varepsilon dH\ge nh+\varepsilon dH.
\end{align*}
The same calculation applies with $+\infty$ when a form vanishes.
Take $T=dH$ in Theorem~\ref{global}. If $\eta_0$ is its constant
for the conjugated forms, take $\eta=d\eta_0$ in Theorem~\ref{poly}.
The index depends on $H$ even when a common polynomial factor
reduces the projective height below $dH$.

\step{Trace to the ground field}
Let $u_1,\ldots,u_f$ be a $K$-basis of $F$. For every family $C(m)$
provided by Theorem~\ref{global}, form the $f$ rows with coordinates
\[
 C^{(a)}_j(m)=\Tr_{F/K}(u_a C_j(m)),\qquad 1\le a\le f .
\]
If $C(m)\xx=0$, then every projected row annihilates $\xx$ by
$K$-linearity. If $C_j(m)\ne0$, the map
$u\mapsto\Tr_{F/K}(u C_j(m))$ is a nonzero functional by
separability~\cite[Tag 0BIL]{Stacks}. It cannot vanish on a basis.
Hence at least one of the projected rows is nonzero. Using $u=1$
alone could fail, since $\Tr_{F/K}(1)=[F:K]$ can vanish in
characteristic $p$.

For each summand in a coordinate we have
\[
 \Tr_{F/K}(u_a A B^{p^m})
     =\sum_{\sigma\in\Gal(F/K)}\sigma(u_a A)\,\sigma(B)^{p^m}.
\]
The factors are fixed elements of $F$ and the sum lies in $K$ for
every $m$. Applying Lemma~\ref{patch} to the finite projected list
preserves the successful rows and their $K$-valuedness and makes
every row eventually nonzero.
\end{proof}

\begin{remark}[A prescribed power of Frobenius]\label{base}
In Theorems~\ref{global} and~\ref{poly} we may replace $p$ in
\eqref{row} and in the choice of index by $\rho=p^b$ for any
integer $b\ge1$. For each final family $C$ take the $b$ subsequences
\[
       D_i(m)=C(bm+i),\qquad 0\le i<b.
\]
Each summand becomes $AB^{p^{bm+i}}=A(B^{p^i})^{\rho^m}$.
Let $Y$ denote $\eta T$ or $\eta H$ in the respective theorem.
If $\rho^m\le Y<\rho^{m+1}$, the index $r$ with
$p^r\le Y<p^{r+1}$ satisfies $bm\le r<bm+b$. Thus the successful
row $C(r)$ occurs as $D_i(m)$ for $i=r-bm$. The scale constant
is unchanged. Subsequences preserve eventual nonvanishing and,
in Theorem~\ref{poly}, values in $K^n$.
\end{remark}

\begin{example}[Independence over the completion]
Theorem~\ref{poly} can fail if one assumes only independence over
$K$. Let $k$ be infinite and put $t=X^{-1}$. There is a unique
$\beta\in t k[[t]]$ satisfying $\beta=t(1-\beta^2)$, since each
coefficient is determined by the preceding ones. Thus $v(\beta)=1$
and $\beta^2+X\beta=1$. If $\beta$ were rational, this monic equation would give
$\beta\in k[X]$ since $k[X]$ is integrally closed. This contradicts
$v(\beta)=1$, so $\beta\notin K$. The two forms
$L_1=Y_1-\beta Y_2$ and $L_2=\beta L_1$ are independent over $K$
but proportional over $\Kinf$.

Define polynomial columns by
\[
 u_0=(0,1)^{\mathsf t},\qquad u_1=(1,X)^{\mathsf t},\qquad
 u_{h+1}=Xu_h+u_{h-1}\quad(h\ge1).
\]
By induction the second coordinate of $u_h$ is monic of degree $h$,
the first has degree $<h$, and consecutive columns have determinant
$\pm1$. Since $(-\beta)^2=X(-\beta)+1$, the initial values
$-\beta$ and $1-X\beta=\beta^2$ give $L_1u_h=(-\beta)^{h+1}$.
For fixed $H\ge1$ and every $c\in k$, the vector
$\xx_c=u_H+c u_{H-1}$ has maximum degree $H$ and satisfies
\[
 L_1\xx_c=(-\beta)^H(c-\beta),\qquad
 v(L_1\xx_c)+v(L_2\xx_c)=2H+2v(c-\beta)+1\ge2H+1 .
\]
Take $\varepsilon=1$. If the conclusion held, we could fix $H$ so large
that it applies and all listed rows are nonzero at the single index
prescribed by $\eta H$. Any two distinct $\xx_c$ form a basis of
$K^2$ because $\det(u_H,u_{H-1})=\pm1$. Each row could therefore
annihilate at most one $\xx_c$, contradicting the infinitude of $k$.
\end{example}

\newpage
\section{From exceptional lines to plane curves}\label{planesection}

We now specialize Theorem~\ref{poly} to $n=2$. Recall that
$K=k(X)$, that $\alpha\in\Kinf\setminus K$ is algebraic, and that
$N=\deg D$ and $E=v(\alpha-P/D)$ for a reduced fraction $P/D$.
For a nonzero polynomial $G\in k[X,U,V]$ put
\[
 \deg_*G=\max\{\deg_XG,\deg_UG,\deg_VG\}.
\]
\begin{proposition}[Curves of bounded degree]\label{curves}
For every $\varepsilon>0$ there exist $\eta>0$ and positive integers
$L,N_0$ with the following property. Suppose
\[
 N\ge N_0,\qquad E\ge(2+\varepsilon)N,
\]
and let $Q$ be the largest power of $p$ at most $\eta N$. Then there
exists a nonzero polynomial $G\in k[X,U,V]$ such that
\[
 \deg_*G\le L,\qquad G(X,X^Q,P/D)=0 .
\]
\end{proposition}

\begin{proof}
\step{Choosing the two forms}
Let $a\in k[X]$ be the polynomial part of $\alpha$. Thus
$v(\alpha-a)>0$. For $N>0$ the condition on $E$ implies
$v(P/D-a)>0$, and so
\[
  \xx=(P-aD,D)^{\mathsf t},\qquad H(\xx)=N.
\]
Use the independent forms $L_1(Z_1,Z_2)=Z_1-(\alpha-a)Z_2$
and $L_2(Z_1,Z_2)=Z_2$. Their product at $\xx$ satisfies
\[
 |L_1(\xx)L_2(\xx)|=|D|^2|\alpha-P/D|
                  =\exp(2N-E)\le\exp(-\varepsilon N).
\]
Theorem~\ref{poly} supplies a row $(C_1(m),C_2(m))\ne0$
with $C_1(m)(P-aD)+C_2(m)D=0$, where $Q=p^m$ is the largest
power of $p$ at most $\eta N$. Subtracting $aD$ has made the
height in the theorem exactly $N$. Since $D\ne0$ we have
$C_1(m)\ne0$ and
\begin{equation}\label{quotient}
 \frac PD=\frac{A_Q}{B_Q},\qquad
 A_Q=aC_1(m)-C_2(m),\qquad B_Q=C_1(m).
\end{equation}
This division is justified for the selected row. Other rows in the
list can have zero first coordinate at that index. If one wants
every quotient eventually defined, use the indicators in the proof
of Lemma~\ref{patch} for $C_1$ alone, replacing the whole row by
$(1,0)$ on progressions where $C_1$ vanishes identically.
This leaves all successful rows unchanged.

Both $A_Q$ and $B_Q$ are sums of terms $u v^Q$ whose factors
belong to one fixed finite subset of $F$. This follows from the
finiteness of the list in Theorem~\ref{poly}, absorbing $a$ and
the signs into the left factors.

\step{Bounding a space of products}
Include $1$ and $X$ in that finite set, denoted by $\mathcal B$.
For $l\ge1$ let $T_l$ be the $k$-span of all products of at most
$l$ elements of $\mathcal B$. We claim that
\begin{equation}\label{growth}
 \dim_k T_l\le C(l+1)
\end{equation}
for a constant $C$ depending only on the fixed data.
Indeed, let $\kappa$ be the full constant field of $F$ and choose
an effective divisor $\Delta$ bounding the poles of every element
of $\mathcal B$. Each product of at most $l$ elements then has
poles bounded by $l\Delta$, so $T_l\subset\PoleSpace(l\Delta)$ and
\[
 \dim_k T_l\le [\kappa:k]\dim_\kappa\PoleSpace(l\Delta)
             \le [\kappa:k](1+l\deg\Delta).
\]
The last inequality is the elementary upper bound~\eqref{cost}.
The factor $[\kappa:k]$ is necessary here because the linear relation
we seek has coefficients in the original field $k$.

\step{Counting monomials}
For an integer $L\ge1$ consider the $(L+1)^3$ elements
\begin{equation}\label{rectangle}
 X^h(X^Q)^i A_Q^j B_Q^{L-j},\qquad 0\le h,i,j\le L.
\end{equation}
Expansion expresses each as a sum of products
\[
 \big(X^h u_1\cdots u_L\big)
 \big(X^i v_1\cdots v_L\big)^Q,\qquad u_b,v_b\in\mathcal B .
\]
Both factors before exponentiation belong to $T_{2L}$, since
$h,i\le L$. Expanding in a $k$-basis $w_1,\ldots,w_M$ of $T_{2L}$
puts~\eqref{rectangle} in $\operatorname{span}_k\{w_b w_c^Q:1\le b,c\le M\}$,
since $Q$th powers of constants still lie in $k$.

Choose $L$ so large that $(L+1)^3>C^2(2L+1)^2\ge M^2$.
There is a nontrivial $k$-linear relation among~\eqref{rectangle}.
Dividing it by $B_Q^L$ gives
\[
 \sum_{0\le h,i,j\le L}\gamma_{hij}X^h(X^Q)^i(P/D)^j=0.
\]
The formal polynomial $\sum\gamma_{hij}X^hU^iV^j$ is nonzero
since the monomials are distinct. This proves the proposition.
\end{proof}

\subsection{Can the curve be fixed?}
Over a finite field the degree bound gives a finite list of curves.
Over an infinite field even a single formula for the approximants
may require infinitely many curves.

\begin{example}\label{moving}
Let $k=\F_p(t)$ with $t$ transcendental and $s>2$ a power of $p$. Put
\[
 \alpha=\sum_{j\ge0}(t/X)^{s^j},\qquad
 y_n=\sum_{j=0}^n(t/X)^{s^j},\qquad N_n=s^n .
\]
As in Section~\ref{intro}, $\alpha$ is irrational and
$\alpha^s-\alpha=-t/X$. Each $y_n$ has reduced denominator $X^{N_n}$
and error order $sN_n$. For $Q_n=N_n$ we have
\[
 XU^s(V^s-V)+tU^s-Xt^{sN_n}=0
 \quad\text{at}\quad (U,V)=(X^{Q_n},y_n).
\]
The identity $y_n=\alpha-(\alpha^s)^{s^n}$ gives a single formula
for all these approximants. Nevertheless, no fixed nonzero $G\in K[U,V]$ vanishes at infinitely
many of these points, even if $Q_n$ is any sequence of powers of
$p$ with $Q_n/N_n$ bounded above and bounded away from zero.

Suppose otherwise. Passing to a subsequence we may fix
$Q_n/N_n=c$, since these ratios are integral powers of $p$.
Put $f(V)=V^s-V+t/X$. Eliminate $V$ using
\[
 H(U,W)=\operatorname{Res}_V\big(G(U,V),W-f(V)\big).
\]
This polynomial is nonzero. Over an algebraic closure of $K(U)$
it is a nonzero constant times the product of $W-f(v)$ over the
roots $v$ of $G(U,V)$, with multiplicity. For a constant in $V$
the resultant is $G^s$. After clearing denominators write
$H=\sum h_{ij}(X)U^iW^j$ with $h_{ij}\in k[X]$. Since
$f(y_n)=t^{sN_n}X^{-sN_n}$, the common root gives
\[
 0=H(X^{Q_n},f(y_n))
   =\sum_{i,j} h_{ij}(X)t^{jsN_n}X^{(ic-js)N_n}.
\]
Group by $\theta=ic-js$, omitting zero coefficients. For large $n$
the groups have disjoint ranges of $X$-exponents since the $h_{ij}$
have bounded degree. In each group the polynomial
$\sum_{ic-js=\theta}h_{ij}(X)T^j$ is nonzero, as $j$ determines $i$.
Yet it vanishes at infinitely many distinct $t^{sN_n}$, a contradiction.
This also rules out any finite list, even over $\bar k(X)$.
\end{example}

\section{Uniform estimates on curves of bounded degree}\label{heightsec}

For a nonzero fraction $z=A/B\in K$ in lowest terms, define
$h(z)=\max\{\deg A,\deg B\}$ and put $h(0)=0$.
Then $h(z^b)=bh(z)$ for each positive integer $b$, since $A^b$
and $B^b$ are still coprime. A quotient before cancellation gives
only an upper bound for its height. In particular we cannot
read the denominator degree directly from~\eqref{quotient}.

We will use a simple uniform bound on rational roots. If
$0\ne C(X,U)\in k[X,U]$ and $x\in K$ satisfies $C(X,x)=0$,
then
\begin{equation}\label{root}
 h(x)\le\deg_X C .
\end{equation}
For $x=0$ this is immediate. Otherwise remove any power of $U$
dividing $C$, and write the remaining polynomial as
$\sum_{i=0}^a c_i(X)U^i$ with $c_0c_a\ne0$. For $x=A/B$ in
lowest terms we have $\sum_i c_i A^i B^{a-i}=0$.
Reduction modulo $A$ and modulo $B$ gives $A\mid c_0 B^a$ and
$B\mid c_a A^a$. Coprimality yields $A\mid c_0$ and $B\mid c_a$,
which proves~\eqref{root}.

\subsection{A uniform comparison of the two heights}
We suppress the first argument of $G(X,U,V)$ when we regard it
as a polynomial over $K$. The next estimate is uniform over all
curves of bounded degree, including those with inseparable projections.

\begin{lemma}\label{height}
Let $G\in k[X,U,V]$ have $\deg_*G\le L$ and be irreducible in
$K[U,V]$, with $r=\deg_U G>0$ and $d=\deg_V G>0$. If
$G(x,y)=0$ for $x,y\in K$ and both heights are sufficiently large
in terms of $L$, then
\[
 h(y)=\frac rd\,h(x)+O_L\big(\sqrt{h(x)}\big).
\]
\end{lemma}
\begin{proof}
\step{An auxiliary identity with controlled coefficients}
Let $\mathcal P_{a,c}$ be the $K$-space of polynomials in $U,V$
of $U$-degree at most $a$ and $V$-degree at most $c$.
Fix an integer $b\ge d$ and put $a=\lfloor rb/d\rfloor\ge r$.
Seek a nonzero triple of polynomials satisfying
\begin{equation}\label{Hidentity}
 H_1-V^bH_0=G T,\qquad
 H_0,H_1\in\mathcal P_{a,d-1},\quad T\in\mathcal P_{a-r,b-1}.
\end{equation}
Comparing coefficients in $\mathcal P_{a,b+d-1}$ gives a homogeneous
linear system with $(a+1)(b+d)$ equations. The number of unknowns
exceeds this by
\[
 2(a+1)d+(a-r+1)b-(a+1)(b+d)=(a+1)d-rb>0 .
\]
The entries of the system are polynomials in $X$ of degree at most
$L$. By the construction in Section~\ref{minorssec}, there
is a nonzero solution with all coefficients in $k[X]$ of degree at
most
\[
 C_b=(a+1)(b+d)L=O_L(b^2).
\]
Here $H_0\ne0$, since otherwise $H_1=GT$ and $\deg_V H_1<d$
would force $T=H_1=0$.

\step{Uniform exclusion of exceptional points}
Since $G$ is irreducible in $K[U,V]$ and $d>0$, it is primitive as
a polynomial in $V$ over $K[U]$. Gauss's lemma gives irreducibility
in $K(U)[V]$. As $0\le \deg_V H_0<d$, we have
$\gcd(G,H_0)=1$ in that ring. Hence
\[
 C(X,U)=\operatorname{Res}_V(G,H_0)\in k[X,U]
\]
is nonzero. Its Sylvester determinant uses $\deg_V H_0$ rows from
$G$ and $d$ rows from $H_0$. Consequently
\[
 \deg_X C\le(d-1)L+dC_b\le C_* b^2
\]
with $C_*=5L^2$. Indeed $a+1\le 2rb/d$ and $b+d\le2b$,
so $dC_b\le4Lrb^2$. If $H_0(x,y)=0$
then $C(X,x)=0$ because the two specialized polynomials have a
common root. This implication also holds if a leading coefficient
vanishes on specialization. In fact the resultant belongs to
the ideal generated by $G,H_0$ in $k[X,U,V]$, by the adjugate
identity for the Sylvester matrix. By
\eqref{root}, therefore, whenever $h(x)>C_* b^2$ we may divide
in~\eqref{Hidentity} to obtain
\[
 y^b=H_1(x,y)/H_0(x,y).
\]

\step{Taking heights after reduction}
Write $x=A/B$, $y=C'/D$ in reduced form. If
$H_\nu=\sum h^{(\nu)}_{ij}U^iV^j$, then for $\nu=0,1$ the expression
\[
 B^a D^{d-1}H_\nu(x,y)
  =\sum_{i,j} h^{(\nu)}_{ij}\,
     A^i B^{a-i}(C')^j D^{d-1-j}
\]
is a polynomial in $X$ of degree at most $a h(x)+(d-1)h(y)+C_b$.
Their quotient is $y^b$. Cancelling common factors can only lower
this degree bound. Hence
\[
 b h(y)=h(y^b)\le a h(x)+(d-1)h(y)+C_b .
\]
Choose $b=\lfloor\sqrt{h(x)/(2C_*)}\rfloor$. For $h(x)$ sufficiently
large in terms of $L$, this gives $b\ge2d$ and $C_*b^2<h(x)$.
Using $a\le rb/d$ gives
\[
 h(y)\le\frac{a h(x)+C_b}{b-d+1}
 \le\frac rd h(x)+O_L\big(h(x)/b+b\big)
 =\frac rd h(x)+O_L\big(\sqrt{h(x)}\big).
\]
Here we used $b-d+1\ge b/2$ and
$b/(b-d+1)=1+O_L(1/b)$. The same argument interchanging $x,y$
and $r,d$, with the auxiliary integer now chosen in terms of
$h(y)$, gives
$h(x)\le(d/r)h(y)+O_L(\sqrt{h(y)})$.
The first bound implies $h(y)=O_L(h(x))$, so the second gives
the desired lower bound as well.
\end{proof}

\subsection{The error}
At infinity we can read off the order of the approximation error
from the equation itself. The argument allows the coefficients
of the curve to vary with the point.

\begin{lemma}\label{error}
Fix $L\ge1$ and $\alpha\in\Kinf\setminus K$.
There exists a finite set of pairs $(\lambda,c)\in\QQ^2$ depending
only on $L,\alpha$ such that, for every sufficiently large integer
$Q$, every nonzero $G\in k[X,U,V]$ with $\deg_*G\le L$, and every
$y\in K$ with $G(X^Q,y)=0$, one has
\[
 v(y-\alpha)=\lambda Q+c
\]
for one of these pairs.
\end{lemma}
\begin{proof}
Write the translated polynomial, after collecting like terms, as
\[
 G(U,\alpha+Z)=\sum_{(i,j)\in I} g_{ij}U^i Z^j,
 \qquad 0\ne g_{ij}\in\Kinf .
\]
Translation is an automorphism of the polynomial ring over $\Kinf$,
so $I$ is a nonempty subset of $\{0,\ldots,L\}^2$. All coefficients
$g_{ij}$ belong to the same finite-dimensional $k$-space
\[
 \operatorname{span}_k\{X^h\alpha^u:0\le h,u\le L\}.
\]
In a finite-dimensional $k$-space of Laurent series the orders of
nonzero elements form a finite set. Indeed elements with pairwise
distinct orders are linearly independent over $k$, since the term
of smallest order in a nontrivial linear combination cannot cancel.
Thus the possible values of $v(g_{ij})$ form a finite set independent
of $G$.

Put $Z=y-\alpha$. This is
nonzero by irrationality. In the sum giving $G(X^Q,y)=0$ the orders
of the terms are
\[
 v(g_{ij})-iQ+j\,v(Z).
\]
If one term had strictly smaller order than every other term, its
leading coefficient could not cancel. Hence two distinct indices
$(i,j),(i',j')$ give the same minimal order. If $j=j'$, equality
would give $(i-i')Q=v(g_{ij})-v(g_{i'j'})$ with $i\ne i'$.
This excludes all but finitely many $Q$, uniformly over the finitely
many choices of indices. For larger $Q$ we must have $j\ne j'$ and
\begin{equation}\label{slope}
 v(Z)=\frac{i-i'}{j-j'}\,Q+
       \frac{v(g_{i'j'})-v(g_{ij})}{j-j'} .
\end{equation}
All coefficient orders range over a fixed finite set of integers,
and there are only finitely many pairs of indices. This proves the
assertion.
\end{proof}

\subsection{Rationality and local finiteness}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $\varepsilon>0$ and take the constants in
Proposition~\ref{curves}. Suppose $N$ is large and $E\ge
(2+\varepsilon)N$. For the corresponding $Q$ and polynomial take
an irreducible factor $G$ in $k[X,U,V]$ vanishing at
$(X,X^Q,P/D)$. It still satisfies $\deg_*G\le L$ since degrees
add in each variable. It cannot depend on $X$ alone, and is
irreducible over $K$ in $U,V$ by Gauss's lemma.

Put $x=X^Q$ and $y=P/D$. We have
\[
 h(x)=Q>\eta N/p,\qquad
 h(y)=\max(\deg P,N)=N+\max(0,-v(\alpha)).
\]
The second formula uses reduction and $v(y)=v(\alpha)$, which
holds since $E>v(\alpha)$ for large $N$. Both heights tend to
infinity. If $G$ involved only one of $U,V$, the corresponding
height would be at most $L$ by~\eqref{root}. Thus $r=\deg_U G$
and $d=\deg_V G$ are both positive. Lemmas~\ref{height}
and~\ref{error} give
\[
 N=\frac rd Q+O_L(\sqrt Q)+O_\alpha(1),\qquad
 E=\lambda Q+c
\]
for a pair $(\lambda,c)$ in a fixed finite rational set. Since
$\eta N/p<Q\le\eta N$ and $1\le r,d\le L$, the first equality
gives $Q=(d/r)N+O_{\alpha,\varepsilon}(\sqrt N)$. Substituting
in the second and dividing by $N$ yields
\begin{equation}\label{answer}
 \frac EN=\frac{d\lambda}{r}+O_{\alpha,\varepsilon}(N^{-1/2}).
\end{equation}
For large $N$ we have $\lambda>0$, since the intercepts are
bounded and $E\ge(2+\varepsilon)N$. The translation in the proof
of Lemma~\ref{error} preserves the bounds $i\le r$ and $j\le d$.
By~\eqref{slope} we have $\lambda=u/w$ for integers
$1\le u\le r$ and $1\le w\le d$. Thus in~\eqref{qapprox} we may take
\[
 S_\varepsilon=\{2\}\cup
 \left\{\frac{du}{rw}: 1\le u\le r\le L,\quad
                       1\le w\le d\le L,\quad r,d,u,w\in\mathbb Z\right\}.
\]
Both the numerator and denominator of every candidate in the
second set are bounded by $L^2$ after reduction.

Now let $\delta>0$. Along any sequence with $N\to\infty$ and
$E/N\to\xi\ge2+\delta$ we eventually have $E/N\ge2+\delta/2$.
The distance from $E/N$ to the fixed finite set $S_{\delta/2}$
therefore tends to zero, so $\xi\in S_{\delta/2}$. This proves
the local finiteness assertion, including its endpoint.

By Section~\ref{intro}, $2\le\mu(\alpha)<\infty$. If $\mu(\alpha)=2$
there is nothing further to show. Otherwise a sequence of reduced
fractions with denominator degrees tending to infinity realizes this
finite limsup as a limit. For example, for each $n$ take a fraction
with $N\ge n$ whose exponent lies within $1/n$ of the supremum for
$N\ge n$. Apply the local finiteness assertion with
$\delta=(\mu(\alpha)-2)/2$ to conclude that $\mu(\alpha)\in\QQ$.
\end{proof}

\begin{example}[The two slopes for Mahler's series]\label{mahler}
Return to $\beta=\sum_{j\ge0}X^{-s^j}$ of Section~\ref{intro}.
To illustrate both lemmas, use the convenient scale $Q=s^n=N$
for its truncations $y_n=\sum_{j=0}^n X^{-s^j}$. This choice is
independent of the cutoff in Proposition~\ref{curves}. We have
\[
 y_n^s-y_n=-X^{-1}+X^{-s^{n+1}},\qquad
 G(U,V)=U^s(V^s-V+X^{-1})-1 .
\]
Indeed $G(X^Q,y_n)=0$. This particular equation is irreducible.
Divide by $U^s$, substitute $V=1/W$ and multiply by $XW^s$.
The resulting polynomial
$(1-XU^{-s})W^s-XW^{s-1}+X$ is Eisenstein at $X$ over $k(U)[X]$.
This proves irreducibility over $K(U)$ by taking reciprocals, and
$G$ is primitive over $K[U]$. Clearing the coefficient denominator
$X$ gives a polynomial in $k[X,U,V]$. The bidegree $(s,s)$
gives $N/Q\to1$, in agreement with $N=s^n$. Translation gives
$G(U,\beta+Z)=U^s(Z^s-Z)-1$. Since $v(y_n-\beta)>0$, the terms
of lowest order give $E=sQ$, so~\eqref{answer} recovers $s$.
\end{example}

\begin{remark}[Why the fractions must be reduced]
Take $s=3$ in characteristic three. The truncations just considered
have $N=3^n$ and $E=3^{n+1}$. If one multiplied both numerator
and denominator by $X^{\lfloor(\sqrt2-1)3^n\rfloor}$ and used the
new denominator degree, the exponents would tend to $3/\sqrt2$,
an irrational number greater than two. The rational functions have
not changed. Reduction is essential for the assertion about all
limits in Theorem~\ref{main}.
\end{remark}

\section{Continued fractions and realization of the spectrum}\label{cf}

Theorem~\ref{main} restricts the growth of the individual partial
quotients of an algebraic Laurent series. We first make this
restriction quantitative. We then give a version of the construction
of Thakur and Schmidt~\cite{T,S} to complete the proof of
Corollary~\ref{spectrum}.

\subsection{Approximation by convergents}
Write $\alpha=[a_0;a_1,a_2,\ldots]$, where $a_0\in k[X]$ and
$\deg a_j>0$ for $j\ge1$. The expansion is obtained by taking the
polynomial part and then inverting the remainder at each step.
If $\alpha$ is irrational the algorithm never terminates. For the
convergents $P_j/D_j=[a_0;a_1,\ldots,a_j]$ use the matrix identity
\[
 \prod_{i=0}^j
 \begin{pmatrix}a_i&1\\1&0\end{pmatrix}
 =
 \begin{pmatrix}P_j&P_{j-1}\\D_j&D_{j-1}\end{pmatrix}.
\]
It gives $P_jD_{j-1}-P_{j-1}D_j=(-1)^{j+1}$, so the two entries
of each convergent are coprime. All identities use the matrix entries
as given. Normalizing the denominator of the resulting fraction
to be monic preserves its degree. The recurrence
$D_j=a_jD_{j-1}+D_{j-2}$, with $D_{-1}=0,\ D_0=1$, gives
\[
 N_j=\deg D_j=\sum_{i=1}^j\deg a_i,
\]
since $\deg(a_jD_{j-1})>\deg D_{j-2}$. For the complete quotient
$\alpha_{j+1}=[a_{j+1};a_{j+2},\ldots]$ we have
$|\alpha_{j+1}|=|a_{j+1}|$ and
\[
 \alpha=\frac{P_j\alpha_{j+1}+P_{j-1}}
              {D_j\alpha_{j+1}+D_{j-1}} .
\]
The two terms in the denominator have different absolute values,
so $|D_j\alpha_{j+1}+D_{j-1}|=|D_j|\,|a_{j+1}|=|D_{j+1}|$.
Subtracting $P_j/D_j$ and using the determinant identity gives
\begin{equation}\label{cferror}
 |\alpha-P_j/D_j|
 =\frac{1}{|D_j|\,|D_{j+1}|},\qquad
 v(\alpha-P_j/D_j)=N_j+N_{j+1}=2N_j+\deg a_{j+1}.
\end{equation}

Conversely, if $|\alpha-P/D|<|D|^{-2}$, choose $j$ so that
$|D_j|\le|D|<|D_{j+1}|$. Both $P/D$ and $P_j/D_j$ lie within
distance strictly less than $1/|DD_j|$ of $\alpha$, by the
hypothesis and~\eqref{cferror}. Consequently
$|P D_j-P_jD|<1$. A polynomial of absolute value less than one
is zero. Hence $P/D=P_j/D_j$. Both fractions are reduced, so their
denominators have the same degree. It follows that
\begin{equation}\label{limcf}
 \mu(\alpha)=1+\limsup_{j\to\infty}\frac{N_{j+1}}{N_j}
   =2+\limsup_{j\to\infty}\frac{\deg a_{j+1}}{N_j}.
\end{equation}
The ratios are taken for $j\ge1$. Indeed the convergent exponents
are all greater than two and every nonconvergent has exponent
at most two.

\begin{corollary}\label{positive}
For an irrational algebraic $\alpha$ as in Theorem~\ref{main},
all positive subsequential limits of
$\deg a_{j+1}/\deg D_j$ are rational. For every $\delta>0$ only
finitely many of these limits are at least $\delta$. Moreover, along
any subsequence on which $\deg a_{j+1}/N_j$ tends to $\tau>0$,
\[
 \deg a_{j+1}=\tau N_j+O_{\alpha,\tau}(\sqrt{N_j}).
\]
\end{corollary}
\begin{proof}
By~\eqref{cferror}, adding two to such a limit gives an element
of $\cL(\alpha)$. The first two conclusions follow from
Theorem~\ref{main}. For the estimate, apply~\eqref{qapprox} with
$\varepsilon=\tau/2$. The convergent exponents tend to $2+\tau$,
so any closest point of the finite set $S_{\tau/2}$ must eventually
equal $2+\tau$. Multiplying the bound by $N_j$ gives the result.
\end{proof}

\subsection{Realizing each rational value}
\begin{proof}[Proof of Corollary~\ref{spectrum}]
One inclusion follows from Theorem~\ref{main} and the lower bound
in Section~\ref{intro}. To prove the other inclusion, we construct
all partial quotients in $k[X]$. Any infinite sequence of nonconstant
polynomials $a_i$, $i\ge1$, defines an irrational series
$[0;a_1,a_2,\ldots]$. Indeed consecutive convergents have difference
of absolute value $1/|D_jD_{j+1}|$ by the determinant identity.
These values strictly decrease to zero, so the convergents converge
in $\Kinf$, with distance to the limit equal to the first omitted
difference. If the limit were $P/D\in K$, then for large $j$
the nonzero polynomial $PD_j-P_jD$ would have absolute value
$|D|/|D_{j+1}|<1$, an impossibility.
Applying the same convergence argument to every tail
$z_i=[0;a_i,a_{i+1},\ldots]$ gives $|z_i|=|a_i|^{-1}<1$.
Passing to the limit in the finite fractions gives
$1/z_i=a_i+z_{i+1}$. Thus the continued fraction algorithm
recovers the prescribed partial quotients.

The value $2$ is attained by $\alpha=[0;X,X,\ldots]$ since
$\alpha=1/(X+\alpha)$ and~\eqref{limcf} applies.
Fix a rational number $\rho>2$, and write $R=\rho-1>1$.
Choose a power $s$ of $p$ with $s>R$. We first choose finitely
many rational numbers $r_1,\ldots,r_h$ satisfying
\[
 1<r_i\le R,\qquad \max_i r_i=R,\qquad
 \prod_{i=1}^h r_i=s .
\]
To do this, take the least integer $h$ with $R^h\ge s$, set
$r_1=\cdots=r_{h-1}=R$ and $r_h=s/R^{h-1}$. Since $h\ge2$ and
$R^{h-1}<s$, these numbers have the stated properties.

Choose a positive integer $S_0$ clearing the denominators of the
partial products $r_1\cdots r_i$ for $1\le i\le h$. Extend the
$r_i$ periodically with period $h$ and put $S_i=r_iS_{i-1}$.
Then $S_{i+h}=sS_i$ for $i\ge0$. This proves that all $S_i$ are
integers and they are strictly increasing. Set
\[
 a_i=X^{S_i-S_{i-1}}\quad(i\ge1),\qquad
 \alpha=[0;a_1,a_2,\ldots].
\]
The identity $a_{i+h}=a_i^s$ shows that
$[0;a_{h+1},a_{h+2},\ldots]=\alpha^s$. Indeed this holds for
corresponding finite truncations by Frobenius, and
$|u^s-v^s|=|u-v|^s$ allows passage to the limit.
The map $T_a(z)=1/(a+z)$ is represented by
$\left(\begin{smallmatrix}0&1\\1&a\end{smallmatrix}\right)$
of determinant $-1$. Consequently
\[
 \alpha=(T_{a_1}\circ\cdots\circ T_{a_h})(\alpha^s)
       =\frac{A\alpha^s+B}{C\alpha^s+D}
 \quad\text{for some }A,B,C,D\in k[X],\quad AD-BC\ne0 .
\]
The denominator is nonzero since each $T_{a_i}$ is applied to a
tail of absolute value less than one, whereas $|a_i|>1$.
Thus $\alpha$ satisfies $CY^{s+1}-AY^s+DY-B=0$. This polynomial
is nonzero since $s>1$ and the four coefficients are not all zero.

Finally $N_j=S_j-S_0$ by telescoping. Because $S_j\to\infty$ and
the $r_i$ are bounded, we have
\[
 \frac{N_{j+1}}{N_j}
   =r_{j+1}+\frac{(r_{j+1}-1)S_0}{S_j-S_0}
   =r_{j+1}+o(1).
\]
The largest of the periodic ratios is $R$. Formula~\eqref{limcf}
therefore gives $\mu(\alpha)=1+R=\rho$. All the partial quotients
constructed here already belong to $\F_p[X]$. The argument excluding
better nonconvergent approximations applies to all of $k[X]$, so
the exponent remains the same over any extension of the constants.
\end{proof}

\section*{Use of generative AI}
OpenAI's ChatGPT was used extensively to develop the proofs, explore
alternative arguments, draft the text and check the reasoning.
Its contributions include the common shift in the local orders,
the elementary construction of the exceptional hyperplanes using a
single basis and the arguments relating their coefficients to
irrationality exponents.

\end{document}